\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\JI}{\mathrm{J}}
\newcommand{\rk}{\rho}
\newcommand{\up}{{\uparrow}}
\newcommand{\dn}{{\downarrow}}
\newcommand{\cov}{\lessdot}
\newcommand{\GF}{\mathbb{F}_2}

\title[Frankl's conjecture for semimodular lattices]{Frankl's conjecture for semimodular lattices\\ with join-irreducibles of rank at most two}
\author{Jing Qian}
\address{Independent Researcher}
\date{December 29, 2026}
\subjclass[2020]{Primary 06C10; Secondary 05D05, 06A07}
\keywords{Frankl's conjecture, union-closed sets, semimodular lattice, join-irreducible element, geometric lattice}

\begin{document}
\begin{abstract}
The lattice form of Frankl's union-closed sets conjecture asserts that every finite lattice $L$ with at least two elements has a join-irreducible element $j$ lying below at most $|L|/2$ elements. The conjecture is known for lower semimodular lattices and for geometric lattices, and is open for upper semimodular lattices. We prove it for every finite upper semimodular lattice in which each join-irreducible has rank at most two. There is no restriction on the rank of the lattice or on the number of join-irreducibles. Geometric lattices are the case in which all join-irreducibles have rank one. The proof gives a stronger statement, a simultaneous inequality over all elements above $j$, and rests on a double count over ordered pairs of elements.
\end{abstract}
\maketitle

\section{Introduction}

All lattices are finite. A nonzero element $j$ of a lattice $L$ is \emph{join-irreducible} if it has exactly one lower cover, denoted $j_*$. Write $\JI(L)$ for the set of join-irreducibles, $\up x=\{y:y\ge x\}$ and $\dn x=\{y:y\le x\}$. Frankl's union-closed sets conjecture is equivalent to the following statement~\cite{Poonen,BruhnSchaudt}.

\medskip
\noindent\textbf{Frankl's conjecture.} \emph{Every finite lattice $L$ with $|L|\ge2$ has some $j\in\JI(L)$ with $2|\up j|\le|L|$.}
\medskip

It holds for distributive lattices and for lattices in which every interval $[0,x]$ is complemented, in particular for geometric lattices~\cite{Poonen} (see also~\cite{HL}), for modular lattices~\cite{AbeNakano}, for lower semimodular lattices~\cite{Reinhold}, for dismantlable lattices~\cite{JWK}, and for lattices of breadth at most two or whose top is a join of two join-irreducibles~\cite{AWZ,JoshiWaphare}. For \emph{upper} semimodular lattices it is open in general. The known cases there include strong semimodular lattices~\cite{Abe}, lattices with more than $\frac58 2^{|\JI(L)|}$ elements and planar lattices~\cite{CzedliSchmidt}, and lattices with at most three join-irreducibles that are not atoms~\cite{JoshiWaphare}. Recent preprints~\cite{Rehwaldt,Shimizu,Wang} announce the conjecture for all lattices of length at most five.

We write \emph{semimodular} for upper semimodular. A semimodular lattice is graded, and we write $\rk$ for its rank function, with $\rk(0)=0$. The atoms are the join-irreducibles of rank one. A geometric lattice is a semimodular lattice in which there are no others. We allow the next rank.

\begin{theorem}\label{thm:main}
Let $L$ be a finite semimodular lattice with $|L|\ge2$ in which every join-irreducible has rank at most two. Then $L$ has a join-irreducible $j$ such that
\begin{equation}\label{eq:S}
 |\up y|-1\ \le\ \bigl|\{w\in L:\ j\nleq w,\ w\nleq y\}\bigr|\qquad\text{for every }y\ge j .
\end{equation}
In particular $2|\up j|\le|L|$, so $L$ satisfies Frankl's conjecture.
\end{theorem}

The last sentence follows from \eqref{eq:S} at $y=j$. The right side is then $|L|-|\up j|-(|\dn j|-1)$, and $|\dn j|\ge2$, so $|\up j|-1\le|L|-|\up j|-1$.

We say that $j$ is \emph{good} if \eqref{eq:S} holds, and that $y\ge j$ \emph{obstructs} $j$ if \eqref{eq:S} fails at $y$. The element $y=1$ never obstructs.

The theorem covers lattices outside the classes listed above. Example~\ref{ex:cyclic} gives, for each $n\ge4$, a lattice of rank $n$ in the class with exactly $n$ join-irreducibles that are not atoms, and which is not strong. For $n\ge6$ it belongs to none of the classes above. Thus neither the number of non-atoms nor the rank is bounded.

\subsection*{Outline} If the elements $j_*$ do not join to the top, a lifting argument produces a good join-irreducible (Lemma~\ref{lem:lift} and Corollary~\ref{cor:easy}). This case is due to Joshi and Waphare~\cite{JoshiWaphare}. Otherwise the atoms join to the top. For a join-irreducible $t$ of rank two with an obstruction, we show that many elements $w$ satisfy $t\le t_*\vee z_w$, where $z_w$ is an auxiliary join of atoms attached to $w$. Summing over a chosen set of such $t$ below each element gives a lower bound. Rank considerations give an upper bound for the same sum, and the two are incompatible.

\section{Preliminaries}

Throughout, $P$ is a finite semimodular lattice, so $x\wedge y\cov x$ implies $y\cov x\vee y$. We use the following standard facts. The rank function satisfies $\rk(x\vee y)+\rk(x\wedge y)\le\rk(x)+\rk(y)$. If $g\in\JI(P)$ satisfies $g_*\le x$ and $g\nleq x$, then $g\wedge x=g_*$, and so $x\cov x\vee g$. In particular, joining with an atom not below $x$ raises the rank by one. Every element is the join of the join-irreducibles below it.

\begin{lemma}[Lifting]\label{lem:lift}
Let $a\le y<z$ in $P$. Suppose there are a set $T\subseteq\JI(P)$ and an element $w_0\le z$ such that
\[
 y\vee\bigvee T=z,\qquad g_*\le w_0\ \text{ for all }g\in T,\qquad a\nleq w_0 .
\]
Then there is $w$ with $w_0\le w\le z$, $a\nleq w$ and $y\vee w=z$.
\end{lemma}
\begin{proof}
Start with $w=w_0$. While $y\vee w<z$, choose $g\in T$ with $g\nleq y\vee w$. Then $g_*\le w$ and $g\nleq w$, so $w\cov w\vee g$. If $a\le w\vee g$, then $w<w\vee a\le w\vee g$, so $w\vee g=w\vee a\le w\vee y$, contrary to the choice of $g$. Replace $w$ by $w\vee g$. The process terminates because $w$ strictly increases and stays below $z$.
\end{proof}

\begin{corollary}[cf.~{\cite{JoshiWaphare}}]\label{cor:easy}
If $r=\bigvee_{t\in\JI(P)}t_*$ is not the top of $P$ and $|P|\ge2$, then every $j\in\JI(P)$ with $j\nleq r$ is good, and such a $j$ exists.
\end{corollary}
\begin{proof}
The join-irreducibles join to $1$, so some $j\nleq r$. Let $y\ge j$ and $z>y$. Apply Lemma~\ref{lem:lift} with $a=j$, with $T$ the set of all join-irreducibles below $z$, and $w_0=\bigvee_{g\in T}g_*\le r$. It gives $w=w(z)$ with $j\nleq w$ and $y\vee w=z$. Since $z>y$, we have $w\nleq y$. The elements $w(z)$ are distinct because $z=y\vee w(z)$. This gives $|\up y|-1$ distinct elements counted on the right of \eqref{eq:S}.
\end{proof}

The half bound in this case is contained in the proof of the main theorem of~\cite{JoshiWaphare}, by a similar lifting. We include the short argument because we need \eqref{eq:S}.

\begin{lemma}\label{lem:cube}
Suppose the atoms of $P$ join to $1$. Let $y<1$ and $k=\rk(1)-\rk(y)$, and let $i\le y$. Put $b_i=|\{w\in P:i\nleq w\}|$ and $d=|\{w\le y:i\nleq w\}|$. Then
\[
 |\{w\in P:i\nleq w,\ w\nleq y\}|\ \ge\ (2^k-1)\,d ,
\]
and hence this number is at least $(1-2^{-k})\,b_i$.
\end{lemma}
\begin{proof}
Choose atoms $a_1,\dots,a_k$ with $y\cov y\vee a_1\cov\cdots\cov y\vee a_1\vee\cdots\vee a_k=1$. For $S\subseteq\{1,\dots,k\}$ put $a_S=\bigvee_{s\in S}a_s$. For any $v\le y$ and any $S$, add the atoms $a_s$, $s\in S$, to $v$ in increasing order of index. At each step the new atom $a_s$ is not below $y\vee a_1\vee\cdots\vee a_{s-1}$, so it is not below the current element. Therefore
\begin{equation}\label{eq:rank}
 \rk(v\vee a_S)=\rk(v)+|S|\qquad(v\le y).
\end{equation}

We claim $(w\vee a_S)\wedge y=w$ for $w\le y$. Let $v$ be the left side. Then $w\le v\le w\vee a_S$, so $v\vee a_S=w\vee a_S$. As $v\le y$, \eqref{eq:rank} gives $\rk(v)=\rk(w)$, so $v=w$.

The pair $(w,S)$ is determined by $x=w\vee a_S$. Indeed $w=x\wedge y$, and $s\in S$ if and only if $a_s\le y\vee x=y\vee a_S$, because $s\notin S$ and $a_s\le y\vee a_S$ would give $y\vee a_{S\cup\{s\}}=y\vee a_S$, contradicting \eqref{eq:rank} with $v=y$.

If $i\nleq w$, then $i\nleq w\vee a_S$, since otherwise $i\le(w\vee a_S)\wedge y=w$. If $S\ne\varnothing$, then $w\vee a_S\nleq y$, since otherwise $w\vee a_S=w$. This gives $(2^k-1)d$ distinct elements of the required kind. If $B$ is their total number, then $b_i=d+B$ and $B\ge(2^k-1)d$, so $B\ge(1-2^{-k})b_i$.
\end{proof}

\begin{lemma}\label{lem:rank}
Suppose every join-irreducible of $P$ has rank at most two and the atoms join to $1$. Let $t\in\JI(P)$ have rank two and satisfy $2|\up t|\le|P|$. If $y$ obstructs $t$, and $k=\rk(1)-\rk(y)$, then $k\ge1$ and $\rk(y)\le k+1$.
\end{lemma}
\begin{proof}
We have $y<1$, so $k\ge1$. Suppose $\rk(y)\ge k+2$. We first show
\begin{equation}\label{eq:second}
 |\up t|-|\up y|\ \ge\ |\up y|-1 .
\end{equation}
For each $z>y$ we find $w$ with $t\le w$, $y\nleq w$ and $y\vee w=z$. These elements are distinct for distinct $z$ and lie in $\up t\setminus\up y$. We use Lemma~\ref{lem:lift} with $a=y$.

If $z=1$, let $T$ be the set of atoms and $w_0=t$. Then $\rk(w_0)=2<\rk(y)$, so $y\nleq w_0$. If $z<1$, choose join-irreducibles $g_1,\dots,g_m\le z$ successively, each not below the join of $y$ with the earlier ones, until that join is $z$. Then $m\le\rk(z)-\rk(y)\le k-1$. Put $T=\{g_1,\dots,g_m\}$ and $w_0=t\vee\bigvee_q(g_q)_*$. Each $(g_q)_*$ has rank at most one, so $\rk(w_0)\le2+(k-1)<\rk(y)$, and again $y\nleq w_0$. In both cases $w_0\le z$, because $t\le y<z$. This proves \eqref{eq:second}.

Let $B=|\{w:t\nleq w,\ w\nleq y\}|$ and $d=|\{w\le y:t\nleq w\}|$, so $|P|-|\up t|=d+B$. Since $y$ obstructs $t$, we have $B\le|\up y|-2$. From $2|\up t|\le|P|$ we get $|\up t|\le d+B$, so
\[
 |\up t|-|\up y|\le d+B-|\up y|\le d-2 .
\]
With \eqref{eq:second} this gives $|\up y|-1\le d-2$. On the other hand, Lemma~\ref{lem:cube} with $i=t$ gives $|\up y|-1>B\ge(2^k-1)d\ge d$, a contradiction.
\end{proof}

\section{Proof of the theorem}

Let $L=P$ be as in Theorem~\ref{thm:main} and suppose, for a contradiction, that no join-irreducible is good. By Corollary~\ref{cor:easy} the elements $t_*$, $t\in\JI(P)$, join to $1$. Each $t_*$ is $0$ or an atom, so the atoms join to $1$.

Put $R=\rk(1)$. We have $R\ge3$. If $R=1$, then $P$ has no join-irreducible of rank two and all $t_*$ are $0$. If $R=2$, a join-irreducible of rank two is the top itself and has a single lower cover, so there is only one atom and the elements $t_*$ join to that atom. Neither is possible. Put
\[
 c=1-\frac1{R-1},\qquad b_i=|\{w\in P:i\nleq w\}|\quad\text{for each atom }i .
\]
Note that $b_i\ge1$.

\subsection*{Choices attached to each element}
For $w\in P$ let $x_w$ be the join of the atoms below $w$. Starting from $x_w$, successively choose join-irreducibles below $w$ that are not below the current join, until the join reaches $w$. All of them have rank two. Let $T_w$ be the chosen set. If $t\in T_w$, then $t_*\le x_w$, so each step raises the rank by exactly one. The same is true if we add only the members of a subset of $T_w$ to $x_w$ in the same order, because the current join is then smaller. Hence
\begin{equation}\label{eq:indep}
 \rk\Bigl(x_w\vee\bigvee E\Bigr)=\rk(x_w)+|E|\qquad(E\subseteq T_w).
\end{equation}
Let $I_w=\{t_*:t\in T_w\}$, a set of atoms below $w$, and let $z_w=\bigvee I_w\le x_w$. For every $i\in I_w$ choose one $t\in T_w$ with $t_*=i$, and let $E_w$ be the set of chosen elements. Then $|E_w|=|I_w|$. If this number is not zero, then $x_w\ne0$, and \eqref{eq:indep} gives
\begin{equation}\label{eq:size}
 |I_w|\le R-1 .
\end{equation}

For $t\in\JI(P)$ of rank two put
\[
 A_t=\bigl|\{w\in P:\ t\le t_*\vee z_w\}\bigr| .
\]

\subsection*{A lower bound}
We claim that for every $t\in\JI(P)$ of rank two, with $i=t_*$,
\begin{equation}\label{eq:lower}
 A_t>c\,b_i .
\end{equation}

Let $w\ge t$ be an element not counted by $A_t$, so $t\nleq i\vee z_w$. We construct $v=v(w)$ with
\begin{equation}\label{eq:v}
 i\le v,\qquad t\nleq v,\qquad t\vee v=w .
\end{equation}
If $w=t$, take $v=i$. If $w>t$, apply Lemma~\ref{lem:lift} with $a=y=t$, $z=w$, $w_0=i\vee z_w$ and $T$ the union of $T_w$ and the set of atoms below $w$. These join to $w$, and all their lower covers lie below $z_w$. The elements $v(w)$ are distinct since $w=t\vee v(w)$.

The elements not above $t$ include the $b_i$ elements not above $i$. They also include the elements $v(w)$, which are above $i$. Therefore
\[
 |P|-|\up t|\ \ge\ b_i+|\up t|-A_t .
\]
If $2|\up t|\ge|P|$, this gives $A_t\ge b_i>c\,b_i$.

Suppose $2|\up t|<|P|$. By assumption some $y$ obstructs $t$. Put $k=R-\rk(y)$. Lemma~\ref{lem:rank} gives $\rk(y)\le k+1$, so $R-1\le2k\le2^k$. We bound the number $B$ of elements $w'$ with $t\nleq w'$ and $w'\nleq y$ from below in two disjoint parts.

First, consider $w>y$ not counted by $A_t$. Then $v(w)$ is not above $t$. It is not below $y$, since otherwise $w=t\vee v(w)\le y$. It is above $i$. There are at least $|\up y|-1-A_t$ such elements $w$, and their $v(w)$ are distinct.

Second, consider the elements not above $i$ and not below $y$. They are not above $t$. By Lemma~\ref{lem:cube} there are at least $(1-2^{-k})b_i$ of them.

Since $y$ obstructs $t$,
\[
 |\up y|-1>B\ge|\up y|-1-A_t+(1-2^{-k})b_i ,
\]
so $A_t>(1-2^{-k})b_i\ge c\,b_i$, using $2^k\ge R-1$. This proves \eqref{eq:lower}.

\subsection*{An upper bound}
For $w,w'\in P$ let
\[
 N(w,w')=\bigl|\{t\in E_w:\ t\le t_*\vee z_{w'}\}\bigr|,\qquad s(w,w')=\bigl|\{i\in I_{w'}:\ i\nleq w\}\bigr| .
\]
We claim $N(w,w')\le c\,s(w,w')$. Let $E$ be the set counted by $N(w,w')$ and write $N=|E|$, $s=s(w,w')$. For $t\in E$ we have $t_*\le x_w$, so
\[
 p:=x_w\vee\bigvee E\ \le\ x_w\vee z_{w'}=:p' .
\]
By \eqref{eq:indep}, $\rk(p)=\rk(x_w)+N$. The atoms of $I_{w'}$ below $w$ are below $x_w$, so $\rk(p')\le\rk(x_w)+s$. Hence $N\le s$. If $s=0$ the claim holds. If $s>0$, then $p\le w$ while $p'$ is above an atom that is not below $w$. Thus $p<p'$ and $N\le s-1$. By \eqref{eq:size} we have $s\le R-1$, so $s-1\le(1-\tfrac1{R-1})s=c\,s$.

\subsection*{Conclusion}
Some join-irreducible has rank two, since the elements $t_*$ join to $1$. If $t$ is one of them, then $t$ is not a join of atoms, so $T_t\ne\varnothing$ and $I_t\neq\varnothing$. Using \eqref{eq:lower} and the bijection $t\mapsto t_*$ from $E_w$ to $I_w$, then exchanging summations and using the upper bound,
\begin{align*}
 c\sum_{w}\sum_{i\in I_w}b_i
 &<\sum_w\sum_{t\in E_w}A_t
 =\sum_{w,w'}N(w,w')\\
 &\le c\sum_{w,w'}s(w,w')
 =c\sum_{w'}\sum_{i\in I_{w'}}b_i .
\end{align*}
The two outer sums are equal, a contradiction. This proves Theorem~\ref{thm:main}.\qed

\section{An example and a remark}

\begin{example}\label{ex:cyclic}
Let $n\ge4$, let $e_0,\dots,e_{n-1}$ be the standard basis of $\GF^n$, with indices modulo $n$, and put
\[
 \ell_i=\langle e_i\rangle,\qquad \pi_i=\langle e_i,\ e_{i+1}+e_{i+2}\rangle .
\]
Let $L_n$ be the set of all sums of subfamilies of these $2n$ subspaces, ordered by inclusion, with the zero space included. It is a lattice whose join is the sum of subspaces, and the meet of $U$ and $W$ is the largest member contained in $U\cap W$.

\emph{Rank is dimension.} Let $U\subsetneq W$ in $L_n$, and choose a generator contained in $W$ and not in $U$. If it is $\ell_i$, or if it is $\pi_i$ with $e_i\notin U$, then $U+\ell_i$ lies in $L_n$. If it is $\pi_i$ with $e_i\in U$, then $U+\pi_i$ does. In each case we obtain a member of $L_n$ inside $W$ whose dimension is $\dim U+1$. So $L_n$ is graded by dimension. It is semimodular, since $\dim(U\vee W)+\dim(U\wedge W)\le\dim(U+W)+\dim(U\cap W)=\dim U+\dim W$.

\emph{Join-irreducibles.} The only generators contained in $\pi_i$ are $\ell_i$ and $\pi_i$. Hence $\pi_i$ has the unique lower cover $\ell_i$, and $\JI(L_n)=\{\ell_i,\pi_i\}$ has exactly $n$ members that are not atoms, all of rank two. Theorem~\ref{thm:main} applies.

\emph{$L_n$ is not strong.} A semimodular lattice is strong if $j\le x\vee j_*$ implies $j\le x$ for all $j\in\JI(L)$ and all $x$. Take $j=\pi_i$ and $x=\ell_{i+1}\vee\ell_{i+2}$. Then $x\vee\ell_i\ge\pi_i$ but $\pi_i\nleq x$. In particular $L_n$ is neither modular nor geometric, and hence not lower semimodular.

\emph{Other known classes.} The atoms $\ell_0,\ell_1,\ell_2$ generate a Boolean lattice with eight elements, so $L_n$ has breadth at least three and is neither planar nor dismantlable. An element of $L_n$ is determined by the generators it contains, and $\pi_i\subseteq U$ implies $\ell_i\subseteq U$. So $|L_n|\le3^n<\frac58\,2^{2n}$. The interval $[0,\pi_i]$ is a chain with three elements, so it is not complemented. Finally, a join of two join-irreducibles has dimension at most four, which is less than $n$ if $n\ge5$, and the length of $L_n$ exceeds five if $n\ge6$.
\end{example}

\begin{remark}
The rank hypothesis is used at the start of the proof, to see that the atoms join to $1$, and in two further places. Lemma~\ref{lem:rank} uses that every $t_*$ has rank at most one. The upper bound uses that the $t_*$ for $t\in T_w$ all lie below the join $x_w$ of the atoms below $w$, which makes the added elements independent over $x_w$. We do not know how to replace this last point when join-irreducibles of rank three are present.
\end{remark}

\section*{Verification and use of AI}
The argument above is complete without computation. As a check on the statements, a short script accompanying this note tested inequality \eqref{eq:S}, the half bound, Lemma~\ref{lem:cube} and inequality \eqref{eq:second} on randomly generated lattices of subspaces with join-irreducibles of rank at most two, and on $L_4,\dots,L_7$. No failure was found. The full hypothesis of Lemma~\ref{lem:rank} never occurred in these tests, so its conclusion and the use of \eqref{eq:lower} for obstructed $t$ rest on the proof alone.

The theorem and a first proof were found with OpenAI's Astra model. Anthropic Claude checked that proof line by line, rewrote it in the present form, wrote the test script independently, and searched the literature. The author directed the work and is responsible for its content.

\end{document}